\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Regular polygons and the convex hull of two touching copies}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\ctr}{c^{\mathrm{tr}}}
\newcommand{\file}[1]{\texttt{#1}}
\DeclareMathOperator{\conv}{conv}

\title[Regular polygons and two touching copies]{Regular polygons and the convex hull of two touching copies}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{52A40, 52A10, 52A38, 51M16}
\keywords{convex polygon, regular polygon, convex hull, area, translate, reflection, volume product}

\begin{document}

\begin{abstract}
Take a convex polygon and a second copy of it that touches it, made by a translation, by a reflection in a point or by a
reflection in a line, and compare the area of the convex hull of both with the area of the polygon. G.Horv\'ath and
L\'angi asked in 2014 whether among all convex $m$-gons the regular one has the smallest maximal ratio, for every
$m\ge3$ and for each of the three kinds of copies. They proved this for small $m$, up to $5$ for translations and point
reflections and up to $4$ for line reflections. We show that the answer is no in all three cases for every $m\ge7$ that
is not of the form $4k+2$. For translations this is an older problem on the largest quadrilateral in a convex $m$-gon.
There the answer for $m\ne9$ follows quickly from a lemma of Du and Ding (2008), and the value for hexagons is due to
Ismailescu, Kim and Wang (2021). If $4$ divides $m$, the regular $m$-gon is not even a local minimum. For hexagons the
answer is yes for point reflections, too, and only affine regular hexagons are optimal. For $m=4k+2$ the regular $m$-gon
is best for translations and point reflections among all centrally symmetric polygons with at most $m$ vertices, by a
theorem of L\'angi and Wang (2025). Without symmetry the cases $m=10,14,18,\dots$ remain open.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}

For a convex polygon $P$ in the plane let $\ctr(P)$, $c_0(P)$ and $c_1(P)$ be the largest value of
\[
  \frac{A(\conv(P\cup P'))}{A(P)},
\]
where $A$ is the area and $P'$ runs through the translates of $P$, through the images of $P$ under the reflections in
points, and through its images under the reflections in lines, always under the condition that $P$ and $P'$ have a common
point. G.Horv\'ath and L\'angi \cite{GL} introduced these numbers for convex bodies in $\RR^n$. The first two go back to
Rogers and Shephard \cite{RS}. In the plane all three are at least $1+4/\pi=2.273\dots$, with equality only for ellipses
in the first two cases and only for circles in the third \cite[Theorems 1, 3 and 4]{GL}.

Let $P_m$ be a regular $m$-gon, and let $t_m$, $p_m$ and $l_m$ be the least values of $\ctr$, $c_0$ and $c_1$ over all convex
$m$-gons. (We take the infimum, because convex $m$-gons can converge to a polygon with fewer vertices.) The last problem of
\cite{GL}, which the survey \cite{G} repeats, asks whether
\begin{equation}\label{eq:question}
  t_m=\ctr(P_m),\qquad p_m=c_0(P_m),\qquad l_m=c_1(P_m)
\end{equation}
for every $m\ge3$, and whether $t_m$ and $p_m$ are attained only by affine regular $m$-gons and $l_m$, for $m\ne4$, only by
regular $m$-gons. The authors proved \eqref{eq:question} for $t_3$, $t_4$, $t_5$, $p_3$, $p_4$, $p_5$, $l_3$ and $l_4$
\cite[Theorem 5]{GL}.

\subsection{The largest quadrilateral in a polygon}\label{sec:quad}

For translations this is an older problem in other words. For a convex body $K$ in the plane let $A_4(K)$ be the area of a
largest convex quadrilateral in $K$, where triangles count as degenerate quadrilaterals. Then
\begin{equation}\label{eq:quad}
  \ctr(K)=1+\frac{2A_4(K)}{A(K)} .
\end{equation}
Here is a proof. For a direction $u$ let $ab$ be a longest chord of $K$ in this direction, let $d_u$ be its length, and let
$w_u$ be the distance between the two support lines of $K$ that are parallel to $u$. If $K$ meets its translate by a vector of
the length $\ell$ in the direction $u$, then $\ell\le d_u$, and the convex hull of both has the area $A(K)+\ell w_u$. So
$\ctr(K)=1+\max_ud_uw_u/A(K)$. Let $c$ and $c'$ be points of $K$ on the two support lines. The segment $cc'$ lies in $K$ and
meets the line $ab$, and this line has only the segment $ab$ in common with $K$. So the segments $ab$ and $cc'$ meet, and
$acbc'$ is a convex quadrilateral with the area $\frac12d_uw_u$. Conversely, a convex quadrilateral in $K$ with a diagonal in
the direction $u$ has at most this area.

So $t_m=1+2f_m(4)$, where $f_n(k)$ is the least share of the area that a largest convex $k$-gon in a convex $n$-gon can have.
To find these numbers is Question~1 of Ismailescu, Kim and Wang \cite{IKW}, who ascribe it to Fleischer, Mehlhorn, Rote, Welzl
and Yap \cite{FMRWY}. In this language the following was known. By a theorem of Sas \cite{Sas} of 1939 a largest quadrilateral
in $K$ has at least the area $\frac2\pi A(K)$, with equality only for ellipses (quoted from \cite[Theorem~1.1]{IKW}). This is
the bound $\ctr(K)\ge1+4/\pi$. Du and Ding \cite[Theorem~1]{DD08} proved $f_5(4)=\frac1{10}(5+\sqrt5)$, which gives the value of
$t_5$ (\cite[Theorem~2.1]{IKW} also refers to \cite{DD06}). Ismailescu, Kim and Wang \cite[Theorem~3.2]{IKW} proved
$f_6(4)=\frac23$, which means $t_6=\frac73$. For $m=5$ and $m=6$ the regular $m$-gon has the least share.

Du and Ding \cite[Lemma~A]{DD08} also computed the share $r(n)$ that a largest quadrilateral has in the regular $n$-gon, and
\eqref{eq:quad} says that $\ctr(P_n)=1+2r(n)$. Their Theorem~3 says that $\frac2\pi\le f_n(4)\le r(n)$ for $n\ge7$, and leaves
open whether the regular $n$-gon has the least share. In most cases the lemma answers this. Since one can cut off small corners,
$f_n(4)$ does not grow with $n$, and the answer is no for $n=m$ if $r(m')<r(m)$ for some $m'<m$. If $m\ge7$ is not of the form
$4k+2$ and $m\ne9$, this is true for the largest $m'<m$ that has this form. Du and Ding do not draw this conclusion. It is the
first inequality of Theorem~\ref{thm:no} below for these $m$. Du, Feng and Tan \cite[Lemma~1 and Theorem~3]{DFT} have the share of a
largest $k$-gon in the regular $n$-gon and the corresponding bounds for every $k$, and also leave this open.

\subsection{One octagon}

Let $O$ be the octagon with the vertices $\pm(9,0)$, $\pm(6,6)$, $\pm(0,8)$ and $\pm(-6,6)$. Its area is $204$. The copy
$O'=O+(18,0)$ touches $O$ in the point $(9,0)$. Since $O$ is symmetric about both coordinate axes, $O'$ is also the image of
$O$ under the reflection in the point $(9,0)$ and under the reflection in the line $x=9$. The convex hull of both has the area
$204+18\cdot16=492$, see Figure~\ref{fig:octagon}. We shall see in Section~\ref{sec:formulas} that no other copy gives more. So
\[
  \ctr(O)=c_0(O)=c_1(O)=\tfrac{492}{204}=\tfrac{41}{17}=2.4117\dots
\]
For the regular octagon all three numbers are $1+\sqrt2=2.4142\dots$ Hence all three equations \eqref{eq:question} are false
for $m=8$. The octagon with the vertices $\pm(4,1)$, $\pm(2,4)$, $\pm(-2,4)$ and $\pm(-4,1)$ is better still. It has
$\ctr=c_0=\frac{31}{13}=2.3846\dots$ and $c_1=\frac1{13}(22+\sqrt{85})=2.4015\dots$

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.27]
\filldraw[fill=black!12,draw=black,thick] (-9,0)--(-6,-6)--(0,-8)--(18,-8)--(24,-6)--(27,0)--(24,6)--(18,8)--(0,8)--(-6,6)--cycle;
\filldraw[fill=white,draw=black] (9,0)--(6,6)--(0,8)--(-6,6)--(-9,0)--(-6,-6)--(0,-8)--(6,-6)--cycle;
\filldraw[fill=white,draw=black] (27,0)--(24,6)--(18,8)--(12,6)--(9,0)--(12,-6)--(18,-8)--(24,-6)--cycle;
\draw[dashed] (9,-10)--(9,10);
\fill (9,0) circle (0.3);
\node at (0,0) {$O$};
\node at (18,0) {$O'$};
\end{tikzpicture}
\caption{The octagon $O$, a touching copy $O'$ and their convex hull. The copy is a translate, the mirror image in the
marked point and the mirror image in the dashed line at the same time.}\label{fig:octagon}
\end{figure}

\subsection{Results}

\begin{theorem}\label{thm:no}
Let $m\ge7$ be an integer that is not of the form $4k+2$. Then
\[
  t_m<\ctr(P_m),\qquad p_m<c_0(P_m),\qquad l_m<c_1(P_m).
\]
\end{theorem}

The proof of the last inequality for $m=9$, $13$, $17$, $21$ and $25$ uses five explicit polygons and a finite computation
with whole numbers. The rest of the paper does not depend on a computer, except for some upper bounds in Table~\ref{tab:small}.
For $m\ne9$ the first inequality is a short step from the lemma of Du and Ding, see Section~\ref{sec:quad}. New for translations are
the case $m=9$ and the fact, shown in Section~\ref{sec:four}, that $P_m$ is not even a local minimum if $4$ divides $m$.
For $m$ divisible by $4$ the first two inequalities also follow from a theorem of L\'angi and Wang \cite{LW}, as we explain
below.

A preprint of Stone \cite{Stone}, put on GitHub on 28 December 2026, three days after the first version of this paper was made
public, also answers the three questions with no: for translations if $m\ne9$, for point reflections, in both cases for all
$m\ge7$ that are not of the form $4k+2$, and for line reflections if $m\ge12$ is divisible by $4$. It also corrects the
value of $p_5$.

\begin{theorem}\label{thm:six}
We have $t_6=p_6=\frac73$. A convex hexagon $P$ satisfies $\ctr(P)=\frac73$ or $c_0(P)=\frac73$ if and only if it is affine
regular.
\end{theorem}

By \eqref{eq:quad} the value of $t_6$ is the theorem of Ismailescu, Kim and Wang \cite[Theorem 3.2]{IKW}. The case of equality
and the statements on $p_6$ and $c_0$ are ours.

Except for the case of equality, the next theorem is a special case of a result of L\'angi and Wang on polygons in normed
planes, public since July 2025 \cite[Theorem 5.1(4) in version 3, last item of Theorem 4.1 in version 1]{LW}. For a convex body $B=-B$ in the plane let $Q_n(B)$ be a
polygon of largest area in $B$ with at most $n$ vertices, and let $I(B)$ be a parallelogram of largest area in $B$ with the
center $0$. They show that for even $n\ge6$ the quotient $\mu_n(B)=2A(Q_n(B))/A(I(B))$ has its largest value for the affine
regular $n'$-gons, where $n'$ is the largest number of the form $4k+2$ with $n'\le n$. If $K=-K$ is a polygon with at most
$n$ vertices, then $Q_n(K)=K$, and \eqref{eq:sym} below says that $\ctr(K)=c_0(K)=1+4/\mu_n(K)$, because $A(I(K))$ is twice
the largest determinant of two vertices of $K$.

\begin{theorem}[L\'angi and Wang \cite{LW}, except for the case of equality]\label{thm:symmetric}
Let $m=4k+2\ge6$, and let $K$ be a centrally symmetric convex polygon with at most $m$ vertices. Then
$\ctr(K)=c_0(K)\ge\ctr(P_m)=c_0(P_m)$, with equality if and only if $K$ is an affine image of $P_m$.
\end{theorem}

We found this theorem before we knew \cite{LW}. Our proof in Section~\ref{sec:symmetric} is different from the one that is
sketched there, and it also gives the case of equality. It uses the inequality of Meyer and Reisner \cite{MR} for the volume
product of polygons. If $m\ge8$ is divisible by $4$, then for $n=m$ the result of L\'angi and Wang says that no centrally
symmetric $m$-gon is better than $P_{m-2}$, and by Proposition~\ref{prop:regular} the regular $m$-gon is worse. With
\eqref{eq:fewer} this gives $t_m<\ctr(P_m)$ and $p_m<c_0(P_m)$ for these $m$.

So for translations and point reflections the first two equations \eqref{eq:question} are true for $m\le6$. They are false for
all larger $m$ with the possible exception of $m=10,14,18,\dots$, and in these cases no centrally symmetric polygon is a
counterexample. For line reflections the cases $m=5$, $6$, $10$, $14$, $18,\dots$ remain open.

The numbers $4k+2$ play a special role for the following reason. By \cite[Theorem 2]{GL} all convex hulls of two touching
translates of $K$ have the same area if and only if $\frac12(K-K)$ is bounded by a Radon curve. Regular $(4k+2)$-gons are
such curves \cite{MS}, and for odd $m$ the polygon $P_m-P_m$ is a regular $2m$-gon. So $P_m$ has this property whenever $4$
does not divide $m$. If $4$ divides $m$, the largest hull occurs only for the translations in the direction of a vertex, and
this leaves room for the improvement in Section~\ref{sec:four}. If $m$ is odd, $P_m$ loses area against $\frac12(P_m-P_m)$. For
$k\ge1$ and point reflections $P_{4k+2}$ is better than the next three regular polygons, and for translations as well, with
the only exception of $P_9$.

For Theorem~\ref{thm:six} we need that every convex hexagon has four vertices that span at least two thirds of its area. This is
the theorem of Ismailescu, Kim and Wang \cite{IKW} in its original form. We give another proof, which also settles the case of equality.

\section{Two formulas}\label{sec:formulas}

We write $\det(a,b)$ for the determinant of two vectors and $R$ for the rotation by $90^\circ$ counterclockwise. So
$\det(a,b)=\langle Ra,b\rangle$.

\begin{lemma}\label{lem:formulas}
Let $P$ be a convex polygon. Then
\begin{equation}\label{eq:tr}
  \ctr(P)=1+\frac1{A(P)}\max\{\det(u,v):u,v\in P-P\},
\end{equation}
and the maximum is attained at vertices of $P-P$. If $P=-P$, then
\begin{equation}\label{eq:sym}
  \ctr(P)=c_0(P)=1+\frac4{A(P)}\max_{a,b}\det(a,b),\qquad
  c_1(P)=1+\frac2{A(P)}\max_{a,b}\bigl(|a||b|+\det(a,b)\bigr),
\end{equation}
where $a$ and $b$ run through the vertices of $P$.
\end{lemma}

\begin{proof}
The polygons $P$ and $P+u$ meet if and only if $u\in P-P$. Their hull is the union of the segments from $z$ to $z+u$ with
$z\in P$. Its area is $A(P)+|u|w$, where $w$ is the width of $P$ perpendicular to $u$, and $|u|w$ is the maximum of
$\det(u,v)$ over $v\in P-P$. This proves \eqref{eq:tr}. The maximum is attained at vertices, since the determinant is linear in
$u$ and in $v$.

Let $P=-P$. Then $P-P=2P$, and the image of $P$ under the reflection in $z$ is $2z-P=P+2z$. This gives the statement about $\ctr$
and $c_0$. For $c_1$ let $L$ be a line that meets $P$. If we move $L$ parallel to itself, the image $P'$ is translated, and the
area of $\conv(P\cup P')$ is a convex function of the position of $L$, by a theorem of F\'ary and R\'edei \cite{FR}. So we may
assume that $L$ touches $P$. Let $e$ be a unit normal of $L$, let $w(e)$ be the width of $P$ in the direction $e$, and let
$L_-$ be the other line parallel to $L$ that touches $P$. The two hulls that belong to $L$ and $L_-$ have together the area
$2A(P)+2w(e)w(Re)$ \cite[proof of Theorem 4]{GL}. Indeed, $L$ cuts the first hull into two congruent halves. One of them consists of $P$ and of the
region between $P$ and $L$ inside the strip that is bounded by the two lines perpendicular to $L$ that touch $P$. The same is true for $L_-$, and $P$ and the
two regions fill a rectangle with the sides $w(e)$ and $w(Re)$. Since $P=-P$, the two hulls are congruent, and each has the area $A(P)+w(e)w(Re)$. Now
\[
  w(e)w(Re)=4\max_a\langle a,e\rangle\max_b\langle b,Re\rangle ,
\]
and for fixed $a$ and $b$ the maximum of $\langle a,e\rangle\langle b,Re\rangle=\langle a,e\rangle\langle R^{-1}b,e\rangle$ over
all unit vectors $e$ is $\frac12(|a||b|+\langle a,R^{-1}b\rangle)=\frac12(|a||b|+\det(a,b))$.
\end{proof}

For the octagon $O$ the largest determinant of two vertices is $72$, for $(9,0)$ and $(0,8)$ and for $(6,6)$ and $(-6,6)$. In both
cases the vectors are perpendicular, and $|a||b|+\det(a,b)=144$. For all other pairs this sum is at most
$54\sqrt2+54<131$. So \eqref{eq:sym} gives $1+\frac{288}{204}=\frac{41}{17}$ for all three numbers.
The second octagon has the area $52$ and the largest determinant $18$, for $(4,1)$ and $(-2,4)$, and there also
$|a||b|+\det(a,b)=\sqrt{340}+18$ is largest.

\section{Regular polygons}\label{sec:regular}

\begin{proposition}\label{prop:regular}
Let $m\ge3$, $x=\pi/m$ and $\sigma=\sin(x/2)$.
\begin{enumerate}
\item[(a)] If $m=4k$, then $\ctr(P_m)=c_0(P_m)=c_1(P_m)=1+\dfrac8{m\sin2x}$.
\item[(b)] If $m=4k+2$, then $\ctr(P_m)=c_0(P_m)=1+\dfrac4{m\sin x}$ and $c_1(P_m)=1+\dfrac2{m\tan(x/2)\cos x}$.
\item[(c)] If $m$ is odd, then
\[
  \ctr(P_m)=1+\frac{2(1-\sigma^2)}{m\sigma\cos x},\qquad c_1(P_m)\ge c_0(P_m)=1+\frac{2(1+\varepsilon\sigma^3)}{m\sigma\cos x},
\]
where $\varepsilon=1$ for $m=4k+3$ and $\varepsilon=-1$ for $m=4k+1$.
\end{enumerate}
In particular $c_0(P_m)\ge\ctr(P_m)$ for all $m$.
\end{proposition}

By \eqref{eq:quad} the formulas for $\ctr$ are those of Du and Ding \cite[Lemma~A]{DD08} for largest quadrilaterals. We include a
short proof.

\begin{proof}
Let $P_m$ have the circumradius $1$. Its area is $\frac m2\sin2x=2m\sigma\cos(x/2)\cos x$. The angles between two vertices are the
multiples of $2x$. If $m$ is even, $P_m$ is centrally symmetric. The largest sine of a multiple of $2x$ is $1$ if $m=4k$ and
$\cos x$ if $m=4k+2$. So (a) and (b) follow from \eqref{eq:sym}, with $1+\cos x=2\cos^2(x/2)$.

Let $m$ be odd. The sides of $P_m-P_m$ are parallel to those of $P_m$ and of $-P_m$, and they have the length $2\sin x$. So $P_m-P_m$
is a regular $2m$-gon with the circumradius $\sin x/\sin(x/2)=2\cos(x/2)$. Since $2m$ is of the form $4k+2$, the largest
determinant of two vertices is $4\cos^2(x/2)\cos(x/2)$, and \eqref{eq:tr} gives $\ctr(P_m)$.

For $c_0$ we note that the area of $\conv(P\cup(2z-P))$ is a convex function of $z$, again by \cite{FR}. So its maximum over
$z\in P_m$ is attained at a vertex, and by symmetry at every vertex. We put this vertex at the origin and the center of $P_m$ at
$(0,1)$. The vertices are $v_j=(\sin2jx,1-\cos2jx)$. The first coordinate is largest for $j=(m+\varepsilon)/4$, where
$2jx=\frac\pi2+\varepsilon\frac x2$ and $v_j=(X,Y)$ with $X=\cos(x/2)$ and $Y=1+\varepsilon\sigma$. The polygon $P_m$ lies above the
horizontal axis and $-P_m$ below it. Their hull consists of both polygons and of four congruent regions. One of them is bounded by the
horizontal axis, the vertical line through $v_j$ and the path $v_0v_1\dots v_j$. Together with the $j$ triangles that the center spans
with the sides of this path it fills the trapezoid with the corners $(0,0)$, $(X,0)$, $(X,Y)$ and $(0,1)$. So its area is
$\frac12X(1+Y)-\frac j2\sin2x$. With $A=A(P_m)$ and $2j\sin2x=(1+\frac\varepsilon m)A$ we get
\[
  c_0(P_m)=2+\frac{2X(1+Y)-2j\sin2x}{A}=1-\frac\varepsilon m+\frac{2+\varepsilon\sigma}{m\sigma\cos x}
  =1+\frac{2+\varepsilon\sigma(1-\cos x)}{m\sigma\cos x},
\]
and $1-\cos x=2\sigma^2$. The reflection in the horizontal axis also maps $P_m$ to $-P_m$, because $P_m$ is symmetric about the
vertical axis. Hence $c_1(P_m)\ge c_0(P_m)$. The last statement holds because $1\pm\sigma^3\ge1-\sigma^2$.
\end{proof}

In (c) there seems to be equality, $c_1(P_m)=c_0(P_m)$. The programs of Section~\ref{sec:programs} find it numerically for odd $m\le25$, and the proofs do not use it.

\section{Better polygons}

\subsection{Multiples of four}\label{sec:four}

Let $m=4n\ge8$ and $x=\pi/m$, and let $v_j=(\cos2jx,\sin2jx)$ be the vertices of $P_m$. Then $v_{j+n}=Rv_j$. We choose a number
$\lambda$ with $1<\lambda\le1/\cos^2x$ and replace the vertices $\pm v_0$ by $\pm\lambda v_0$ and the vertices $\pm v_n$ by
$\pm\lambda^{-1}v_n$. Let $P^\lambda$ be the new polygon. (For $m=8$ and $\lambda=\frac34\sqrt2$ it is similar to the octagon $O$.)

\emph{$P^\lambda$ is a convex $m$-gon.} The central angle between neighboring vertices is $2x$. If three consecutive vertices have the distances
$\rho_1,\rho_2,\rho_3$ from the center, then the corner in the middle is convex if and only if
$\rho_1^{-1}+\rho_3^{-1}>2\rho_2^{-1}\cos2x$. The inverse distances are $\lambda$ for $\pm\lambda^{-1}v_n$, $\lambda^{-1}$ for $\pm\lambda v_0$ and $1$ for all
other vertices. For the vertices $\pm\lambda^{-1}v_n$ the condition is $2>2\lambda\cos2x$, which is true because $\cos2x<\cos^2x$. For all other
vertices the left side is at least $1+\lambda^{-1}\ge1+\cos^2x$ and the right side at most $2\cos2x=4\cos^2x-2$, which is smaller.

\emph{Its area is larger than $A(P_m)$.} Of the $m$ triangles that the center spans with the sides, four are multiplied by
$\lambda$ and four by $\lambda^{-1}$. So $A(P^\lambda)=A(P_m)+2\sin2x\,(\lambda+\lambda^{-1}-2)$.

\emph{We have $|a||b|+\det(a,b)\le2$ for all vertices $a,b$ of $P^\lambda$.} Let $\gamma$ be the angle from $a$ to $b$, so that the left side is
$|a||b|(1+\sin\gamma)$. If $\gamma=90^\circ$, then $|a||b|=1$ by construction. Otherwise $\sin\gamma\le\cos2x$, and the left side is at most
$2|a||b|\cos^2x$. This is at most $2\lambda\cos^2x\le2$ if $|a||b|\le\lambda$. In the only other case both $a$ and $b$ are
$\pm\lambda v_0$. Then $\sin\gamma=0$ and $|a||b|=\lambda^2\le\cos^{-4}(\pi/8)<2$.

Since $\det(a,b)\le|a||b|$, formula \eqref{eq:sym} and Proposition~\ref{prop:regular}(a) give
\[
  \ctr(P^\lambda)=c_0(P^\lambda)\le c_1(P^\lambda)\le1+\frac4{A(P^\lambda)}<1+\frac4{A(P_m)}=\ctr(P_m)=c_0(P_m)=c_1(P_m).
\]
This proves Theorem~\ref{thm:no} for $m=4n$. For $\lambda\to1$ the polygons $P^\lambda$ converge to $P_m$. So $P_m$ is not even a
local minimum of any of the three numbers.

\subsection{Odd numbers: translations and point reflections}

Let $k<m$. If we cut off small corners of $P_k$ until there are $m$ vertices, we get convex $m$-gons that converge to $P_k$. The
three numbers depend continuously on the polygon. Hence
\begin{equation}\label{eq:fewer}
  t_m\le\ctr(P_k),\qquad p_m\le c_0(P_k),\qquad l_m\le c_1(P_k)\qquad(k<m).
\end{equation}

Let $m\ge7$ be odd, and let $k$ be the largest number of the form $4i+2$ below $m$. So $k=m-1$ if $m=4i+3$, and $k=m-3$ if
$m=4i+1$. We put $x=\pi/m$ and $y=\pi/k$. By Proposition~\ref{prop:regular} the inequality $\ctr(P_k)<\ctr(P_m)$ is equivalent to
\begin{equation}\label{eq:trcompare}
  \frac{\sin(x/2)}{x/2}\Bigl(1-\tan^2\frac x2\Bigr)<\frac{\sin y}y,
\end{equation}
since $\cos x/\cos^2(x/2)=1-\tan^2(x/2)$. The left side is at most
$(1-\frac{x^2}{24}+\frac{x^4}{1920})(1-\frac{x^2}4)<1-\frac{7x^2}{24}+\frac{7x^4}{640}$, and the right side is at least $1-\frac{y^2}6$. So it is
enough that
\[
  \Bigl(\frac mk\Bigr)^2=\Bigl(\frac yx\Bigr)^2<\frac74-\frac{21}{320}x^2 .
\]
The right side is larger than $1.73$, because $x\le\pi/7$. The left side is at most $(\frac76)^2<1.37$ for $m=4i+3$, and at most
$(\frac{13}{10})^2=1.69$ for $m=4i+1\ge13$. Thus $t_m\le\ctr(P_k)<\ctr(P_m)$ and
$p_m\le c_0(P_k)=\ctr(P_k)<\ctr(P_m)\le c_0(P_m)$ for all odd $m\ge7$ except $m=9$.

For $m=9$ and point reflections we have $p_9\le c_0(P_6)=\frac73<2.354<c_0(P_9)$. For translations $P_6$ is not good enough. Let $N$ be the
$9$-gon with the vertices
\[
  (-2,-4),\ (0,-5),\ (3,-2),\ (3,3),\ (2,4),\ (0,5),\ (-2,3),\ (-3,1),\ (-3,-3).
\]
Its area is $\frac{91}2$. The polygon $N-N$ is the decagon with the vertices $\pm(6,6)$, $\pm(4,8)$, $\pm(0,10)$, $\pm(-5,5)$ and
$\pm(-6,3)$, and the largest determinant of two of these is $60$. By \eqref{eq:tr} we have
$t_9\le\ctr(N)=1+\frac{120}{91}<2.319<2.320<\ctr(P_9)$.

\subsection{Odd numbers: line reflections}\label{sec:lines}

Let $m$, $k$, $x$ and $y$ be as before. By Proposition~\ref{prop:regular} the inequality $c_1(P_k)<c_1(P_m)$ follows from
\begin{equation}\label{eq:linecompare}
  \frac{\sin(x/2)}{x/2}\cos x<(1+\varepsilon\sigma^3)\,\frac{\tan(y/2)}{y/2}\cos y .
\end{equation}
The left side is at most $(1-\frac{x^2}{24}+\frac{x^4}{1920})(1-\frac{x^2}2+\frac{x^4}{24})<1-\frac{13x^2}{24}+\frac{121x^4}{1920}$. On the right we use
$\frac{\tan(y/2)}{y/2}\cos y\ge(1+\frac{y^2}{12})(1-\frac{y^2}2)=1-\frac{5y^2}{12}-\frac{y^4}{24}$.

Let $m=4i+3\ge11$. Then $\varepsilon=1$ and $y\le1.1x$, and \eqref{eq:linecompare} follows from
$\frac{5y^2}{12}+\frac{y^4}{24}+\frac{121x^4}{1920}\le(0.505+0.125x^2)x^2<\frac{13x^2}{24}$. For $m=7$ we compare the numbers directly:
$c_1(P_6)=\frac53+\frac49\sqrt3<2.437<2.440<c_1(P_7)$.

Let $m=4i+1\ge29$. Then $\varepsilon=-1$, $\sigma^3\le\frac{x^3}8$ and $y\le\frac{29}{26}x$, and \eqref{eq:linecompare} follows from
\[
  \frac{x^3}8+\frac{5y^2}{12}+\frac{y^4}{24}+\frac{121x^4}{1920}\le\Bigl(0.519+\frac x8+0.13x^2\Bigr)x^2<0.535x^2<\frac{13x^2}{24},
\]
where we used $x\le\pi/29<0.109$. In all these cases $l_m\le c_1(P_k)<c_1(P_m)$.

There remain the numbers $m=9$, $13$, $17$, $21$ and $25$, for which $c_1(P_k)>c_0(P_m)$. A computer search found convex $m$-gons $Z_m$ with whole
coordinates and the following bounds.
\begin{center}
\begin{tabular}{lccccc}
\toprule
$m$ & 9 & 13 & 17 & 21 & 25\\
\midrule
$c_1(Z_m)$ is at most & 2.35453 & 2.31152 & 2.29572 & 2.28774 & 2.28336\\
$c_1(P_m)$ is at least & 2.35472 & 2.31223 & 2.29612 & 2.28828 & 2.28388\\
\bottomrule
\end{tabular}
\end{center}
The vertices of $Z_9$ are $(0,467)$, $(\pm287,392)$, $(\pm483,52)$, $(\pm406,-232)$ and $(\pm194,-445)$. Those of the other polygons are in the ancillary file
\file{polygons.json}. The second line of the table comes from Proposition~\ref{prop:regular}. The first line
is a finite computation. Let $L$ be a line that touches a convex polygon $Z$, and let $d$ be a vector normal to $L$. As long as the vertex on $L$ and
the two extreme vertices in the direction of $L$ do not change, the area of the hull is $\alpha+\beta(d)/|d|^2$ with a constant $\alpha$ and a quadratic form
$\beta$, both rational. So $c_1(Z)\le B$ says that finitely many quadratic forms in two variables with rational coefficients are nonnegative, each on
the cone between two rational vectors. This can be decided without rounding. This completes the proof of Theorem~\ref{thm:no}. \qed

\section{Hexagons}\label{sec:six}

\begin{lemma}\label{lem:compare}
We have $c_0(K)\ge\ctr(K)$ for every convex polygon $K$.
\end{lemma}

\begin{proof}
Let $K+u$ be a translate that meets $K$ and for which the hull has the largest area. Then $u=b-a$ with $a,b\in K$, and the segment $ab$ is a longest chord of
$K$ in its direction. So $K$ and $K+u$ have no common interior points, and a line through $b$ separates them. This line and its parallel through $a$ both touch
$K$. After an area preserving affine map we have $a=(0,0)$ and $b=(d,0)$, and $K$ lies in the strip between the lines $x=0$ and $x=d$. Let $(s,h)$ and $(s',-h')$ with $h,h'\ge0$ be a highest and a lowest point of $K$. The area of
$\conv(K\cup(K+u))$ is $A(K)+d(h+h')$.

Let $K_+$ and $K_-$ be the parts of $K$ above and below the horizontal axis. The hull of $K$ and $2b-K$ is symmetric about $b$. So half
of its area lies above the axis. There it contains the part of $K_+$ with $x\le s$, the trapezoid between the axis and the segment from $(s,h)$ to
$(2d-s',h')$, and the image of the part of $K_-$ with $x\le s'$. In the same way, the half of the hull of $K$ and $2a-K$ above the axis contains the
part of $K_+$ with $x\ge s$, the trapezoid between the axis and the segment from $(-s',h')$ to $(s,h)$, and the image of the part of $K_-$ with
$x\ge s'$. The trapezoids have the areas $\frac12(2d-s-s')(h+h')$ and $\frac12(s+s')(h+h')$. All these pieces have together the area $A(K)+d(h+h')$. So the larger one of the
two halves has at least half of this area, and the whole hull has at least the area $A(K)+d(h+h')$.
\end{proof}

\begin{lemma}\label{lem:four}
Every convex hexagon $P$ has four vertices that span a quadrilateral of area at least $\frac23A(P)$. If no four vertices span a larger one, then $P$ is
affine regular.
\end{lemma}

The first statement is \cite[Theorem 3.2]{IKW}.

\begin{proof}
Let $a_1a_2a_3a_4$ be a largest quadrilateral spanned by vertices of $P$, in counterclockwise order. We write $[\dots]$ for twice the area of
a polygon. For a convex quadrilateral this is the determinant of its diagonals. By an affine map we achieve that the diagonals $a_1a_3$ and
$a_2a_4$ are perpendicular and have the length $1$, say
\[
  a_1=(-p,0),\quad a_3=(p',0),\quad a_2=(0,-q),\quad a_4=(0,q'),\qquad p+p'=q+q'=1 .
\]
Then $[a_1a_2a_3a_4]=1$, and $[Q]\le1$ for every quadrilateral $Q$ that is spanned by vertices of $P$. We show that $[P]\le\frac32$, with equality only
if $P$ is affine regular. See Figure~\ref{fig:hexagon}.

Let $b=(-x,-y)$ be another vertex, between $a_1$ and $a_2$. By convexity $x,y\ge0$. From $[ba_2a_3a_4]=p'+x\le1$ and
$[a_1ba_3a_4]=q'+y\le1$ we get $x\le p$ and $y\le q$. Let $e=[a_1ba_2]=py+qx-pq$. Then $e\le pq$, and $[a_1ba_2a_3]=q+e\le1$ and $[a_4a_1ba_2]=p+e\le1$ give
\begin{equation}\label{eq:ear}
  e\le\min(p',q').
\end{equation}
The same holds with the obvious changes for vertices between $a_2$ and $a_3$ and so on. Up to the names of the vertices there are three cases.

\emph{Case 1: both other vertices lie between $a_1$ and $a_2$.} They lie in the triangle with the corners $a_1$, $a_2$ and $(-p,-q)$, and they do not
fill it. So $[P]<1+pq$, and we are done if $pq\le\frac12$. Let $pq>\frac12$ and $n=1-\max(p,q)$. By \eqref{eq:ear} both vertices lie in the part of the
triangle where $e\le n$. This is a trapezoid, and twice its area is $pq-(pq-n)^2/(pq)=2n-n^2/(pq)<2n-n^2$. So
$[P]<1+2n-n^2=2-\max(p,q)^2\le2-pq<\frac32$.

\emph{Case 2: the other vertices are $b$, between $a_1$ and $a_2$, and $c=(z,v)$, between $a_3$ and $a_4$.} Here $0\le z\le p'$ and $0\le v\le q'$, and
$e'=[a_3ca_4]=p'v+q'z-p'q'\le p'q'$. From $[a_1ba_2c]\le1$ and $[a_3ca_4b]\le1$ we get
\begin{equation}\label{eq:opposite}
  p(y+v)+q(x+z)\le1,\qquad p'(y+v)+q'(x+z)\le1 .
\end{equation}
Let $s=p-\frac12$ and $t=q-\frac12$. If $st\le0$, then $e+e'\le pq+p'q'=\frac12+2st\le\frac12$. If $s,t>0$, then the first inequality in
\eqref{eq:opposite} gives
\[
  e+e'=p(y+v)+q(x+z)-2sv-2tz-pq-p'q'\le\tfrac12-2st-2sv-2tz<\tfrac12 ,
\]
and for $s,t<0$ the second one gives $e+e'<\frac12$ in the same way. So $[P]=1+e+e'\le\frac32$. In the case of equality we have $st=0$, $e=pq$ and
$e'=p'q'$. Then $(x,y)=(p,q)$ and $(z,v)=(p',q')$, and \eqref{eq:opposite} says $p+q\le1$ and $p'+q'\le1$. So $p+q=1$, and with $st=0$ we get
$p=q=\frac12$. Then $P$ has the vertices $\pm(\frac12,0)$, $\pm(0,\frac12)$ and $\pm(\frac12,\frac12)$, and it is affine regular.

\emph{Case 3: the other vertices are $b$, between $a_1$ and $a_2$, and $c=(z,-v)$, between $a_2$ and $a_3$.} Here $0\le z\le p'$ and $0\le v\le q$, and
$e'=[a_2ca_3]=p'v+qz-p'q$. We assume that $e+e'\ge\frac12$, that is $[P]\ge\frac32$, and show that $P$ is affine regular and $e+e'=\frac12$. Let
\[
  k=q-\tfrac12,\quad r=q-y,\quad r'=q-v,\quad g=p-x,\quad g'=p'-z .
\]
The last four numbers are not negative, and $e+e'=q-pr-p'r'-q(g+g')$. So our assumption is
\begin{equation}\label{eq:L}
  pr+p'r'+q(g+g')\le k .
\end{equation}
In particular $k\ge0$, that is $q\ge\frac12$. The inequality $[a_1bca_3]=(p+z)y+(p'+x)v\le1$ becomes
$zr+xr'\ge2k-pr-p'r'-q(g+g')$ when we insert $y=q-r$, $v=q-r'$ and $x+z=1-g-g'$. The right side is at least $k$ by \eqref{eq:L}. Since $z\le p'$ and $x\le p$, we get
\begin{equation}\label{eq:M}
  p'r+pr'\ge k .
\end{equation}
By a reflection in the vertical axis we can achieve that $p>\frac12$, or that $p=\frac12$ and $r'\ge r$. Then
\begin{equation}\label{eq:K}
  r'\ge k,\qquad q(g+g')\le(2p-1)r' .
\end{equation}
For $p=\frac12$ the first inequality is clear from \eqref{eq:M}. For $p>\frac12$ we subtract $p'$ times \eqref{eq:L} from $p$ times \eqref{eq:M} and use
$p^2-p'^2=p-p'$. The second one is the difference of \eqref{eq:L} and \eqref{eq:M}, with $r\ge0$.

By \eqref{eq:ear} we have $e\le q'=\frac12-k$ and $e\le p'$. Hence $e'\ge\frac12-e$ is at least $k$ and at least $p-\frac12$. On the other hand
$e'=p'(q-r')-qg'\le p'(q-r')\le\frac12p'$, because $q-r'\le q-k=\frac12$. So
\begin{equation}\label{eq:A}
  k\le p'(k+\tfrac12-r'),\qquad p\le\tfrac23 .
\end{equation}
Finally, $[a_1bca_4]=(p+z)(q'+y)+xv\le1$ says that $(1-g')(1-r)+(p-g)(q-r')\le1$. So
$r\ge(p-g)(q-r')-g'\ge p(q-r')-g-g'$, since $0\le q-r'\le1$. We insert this into \eqref{eq:L} and get
\[
  k\ge p^2(q-r')+p'r'-(p-q)(g+g') .
\]
Here $(p-q)(g+g')\le(2p-1)^2r'$. This is clear for $p\le q$. For $p>q$ it follows from \eqref{eq:K} and $\frac{p-q}q\le2p-1$, which is true because
$q\ge\frac12$. Since $p'-p^2-(2p-1)^2=p(3-5p)$, we arrive at
\begin{equation}\label{eq:F}
  F(k,r')\ge0,\qquad F(k,r')=k-p^2\bigl(k+\tfrac12\bigr)-p(3-5p)\,r' .
\end{equation}
By \eqref{eq:K} and \eqref{eq:A} the point $(k,r')$ satisfies $0\le k\le r'$ and $k\le p'(k+\frac12-r')$. These inequalities describe the triangle with
the corners $(0,0)$, $(0,\frac12)$ and $(\frac12p',\frac12p')$. The function $F$ is linear, and its values at the corners are
\[
  -\tfrac12p^2,\qquad-\tfrac12p(3-4p),\qquad\tfrac12\bigl((1-p)^4-p^4\bigr).
\]
Since $\frac12\le p\le\frac23$, the first two are negative. The third is negative for $p>\frac12$, and it is $0$ for $p=\frac12$. So
\eqref{eq:F} is possible only for $p=\frac12$ and $k=r'=\frac14$. Then $q=\frac34$, and \eqref{eq:L} and \eqref{eq:M} give $g=g'=0$ and $r=\frac14$.
The vertices of $P$ are $(-\frac12,0)$, $(-\frac12,-\frac12)$, $(0,-\frac34)$, $(\frac12,-\frac12)$, $(\frac12,0)$ and $(0,\frac14)$. This is an affine regular
hexagon with $[P]=\frac32$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=4.2]
\draw (-0.5,0)--(0.5,0) (0,-0.62)--(0,0.38);
\draw[thick] (-0.5,0)--(-0.4,-0.42)--(0,-0.62)--(0.5,0)--(0.36,0.27)--(0,0.38)--cycle;
\draw[dashed] (-0.5,0)--(0,-0.62) (0.5,0)--(0,0.38);
\node[left] at (-0.5,0) {$a_1$}; \node[below left] at (-0.4,-0.42) {$b$}; \node[below] at (0,-0.62) {$a_2$};
\node[right] at (0.5,0) {$a_3$}; \node[above right] at (0.36,0.27) {$c$}; \node[above] at (0,0.38) {$a_4$};
\begin{scope}[shift={(1.7,0)}]
\draw (-0.55,0)--(0.45,0) (0,-0.7)--(0,0.3);
\draw[thick] (-0.55,0)--(-0.5,-0.43)--(0,-0.7)--(0.41,-0.42)--(0.45,0)--(0,0.3)--cycle;
\draw[dashed] (-0.55,0)--(0,-0.7)--(0.45,0);
\node[left] at (-0.55,0) {$a_1$}; \node[below left] at (-0.5,-0.43) {$b$}; \node[below] at (0,-0.7) {$a_2$};
\node[right] at (0.45,0) {$a_3$}; \node[below right] at (0.41,-0.42) {$c$}; \node[above] at (0,0.3) {$a_4$};
\end{scope}
\end{tikzpicture}
\caption{Cases 2 and 3 in the proof of Lemma~\ref{lem:four}.}\label{fig:hexagon}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:six}]
Let $P$ be a convex hexagon. The diagonals of a quadrilateral spanned by vertices of $P$ are vectors in $P-P$, and their determinant is twice its area. So
\eqref{eq:tr} and Lemma~\ref{lem:four} give $\ctr(P)\ge1+2\cdot\frac23=\frac73$, with equality only if $P$ is affine regular. By
Lemma~\ref{lem:compare} the same is true for $c_0(P)$. Proposition~\ref{prop:regular} gives $\ctr(P_6)=c_0(P_6)=\frac73$, and both numbers do not change
under affine maps.
\end{proof}

\section{Centrally symmetric polygons}\label{sec:symmetric}

\begin{proof}[Proof of Theorem~\ref{thm:symmetric}]
We may assume that $K=-K$. Let $M$ be the largest value of $\det(a,b)=\langle Ra,b\rangle$ for $a,b\in K$, and let $K^\circ$ be the polar body of $K$. Then
$K\subset M(RK)^\circ$ and therefore $A(K)\le M^2A(K^\circ)$. Meyer and Reisner proved that among all polygons with at most $m$ vertices the volume
product, which is $A(K)A(K^\circ)$ for $K=-K$, is largest for the affine images of $P_m$ and only for them \cite{MR}, see also \cite[Theorem 4.1]{AFZ}. For
$P_m$ it is $\frac m2\sin\frac{2\pi}m\cdot m\tan\frac\pi m=m^2\sin^2\frac\pi m$. Hence
\[
  A(K)^2\le M^2A(K)A(K^\circ)\le M^2m^2\sin^2\frac\pi m ,
\]
and \eqref{eq:sym} gives $\ctr(K)=c_0(K)=1+4M/A(K)\ge1+4/(m\sin\frac\pi m)$. This is the value for $P_m$ by Proposition~\ref{prop:regular}(b). If
there is equality, then $K$ is an affine image of $P_m$.
\end{proof}

This is the argument that G.Horv\'ath and L\'angi use for convex bodies in the plane \cite[Section 2]{GL}, with the inequality for polygons in the place of the
inequality of Blaschke and Santal\'o.

\section{The number \texorpdfstring{$p_5$}{p5}}

In the arXiv version of \cite[Theorem 5]{GL} and in \cite{G} the value of $p_5$ is given as $2+\frac45\sin\frac\pi5=2.470\dots$ Proposition~\ref{prop:regular} gives
$c_0(P_5)=2+\frac85\sin^2\frac\pi5=3-\frac1{\sqrt5}=2.5527\dots$, so there is a small slip in the number. It matters in one place only, Case 2 of the proof, where the
number has to be smaller than $\frac52$. With the correct number the three inequalities of this case no longer contradict each other, and the case only gives
$c_0(P)\ge\frac52$. The theorem itself is right: affine regular pentagons are the only optimal ones, with the corrected value. Here is a proof without cases.

\begin{proposition}\label{prop:five}
Every convex pentagon $P$ satisfies $c_0(P)\ge3-\frac1{\sqrt5}$, with equality only for affine regular pentagons.
\end{proposition}

\begin{proof}
Let $a_1,\dots,a_5$ be the vertices in cyclic order, $S$ the area of $P$ and $A_i$ the area of the triangle $a_{i-1}a_ia_{i+1}$. The hull of $P$ and $2a_i-P$ contains
the triangle with the corners $a_{i-1}$, $a_i$, $2a_i-a_{i+1}$ and the one with the corners $a_{i+1}$, $a_i$, $2a_i-a_{i-1}$. Both have the area $A_i$, and they lie in the two angles
between $P$ and $2a_i-P$. So $c_0(P)\ge2+2A_i/S$ for all $i$. Let $\mu$ be the largest $A_i$, and let $\omega=\frac12(5+\sqrt5)$. We have to show that
$S\le\omega\mu$. A formula of Gauss \cite{SVV} says that
\[
  S^2-S\sum_{i=1}^5A_i+\sum_{i=1}^5A_iA_{i+1}=0 .
\]
Suppose that $S\ge\omega\mu$. The left side is linear in every $A_i$ with the slope $A_{i-1}+A_{i+1}-S\le2\mu-\omega\mu<0$. So it does not increase if we replace the numbers
$A_i$ one after the other by $\mu$. Hence $0\ge S^2-5\mu S+5\mu^2=(S-\omega\mu)(S-(5-\omega)\mu)\ge0$. So $S=\omega\mu$, and all $A_i$ are equal to $\mu$. Then the side
$a_ia_{i+1}$ is parallel to the diagonal $a_{i-1}a_{i+2}$ for every $i$. If we put $a_1=(0,0)$, $a_2=(1,0)$ and $a_5=(0,1)$ by an affine map, this gives $a_3=(\varphi,1)$ and
$a_4=(1,\varphi)$ with $\varphi^2=\varphi+1$. So $P$ is affine regular. The bound for $c_0(P)$ is $2+2/\omega=3-\frac1{\sqrt5}$.
\end{proof}

\section{Small numbers of vertices and open questions}

Table~\ref{tab:small} shows the numbers of the regular polygons and the best upper bounds that we know for $t_m$, $p_m$ and $l_m$. The bounds that
are not numbers of regular polygons belong to explicit polygons in the file \file{polygons.json}. They come from a numerical search with random starts, and we do
not claim that they are optimal.

\begin{table}[ht]
\centering
\begin{tabular}{rcccccc}
\toprule
$m$ & $\ctr(P_m)$ & $t_m$ & $c_0(P_m)$ & $p_m$ & $c_1(P_m)$ & $l_m$\\
\midrule
3 & 3 & $=3$ & 4 & $=4$ & 4 & $=4$\\
4 & 3 & $=3$ & 3 & $=3$ & 3 & $=3$\\
5 & 2.4472 & $=2.4472$ & 2.5528 & $=2.5528$ & 2.5528 & $-$\\
6 & 2.3333 & $=7/3$ & 2.3333 & $=7/3$ & 2.4365 & $-$\\
7 & 2.3546 & $\le7/3$ & 2.4408 & $\le7/3$ & 2.4408 & $\le2.4193$\\
8 & 2.4142 & $\le2.3275$ & 2.4142 & $\le7/3$ & 2.4142 & $\le2.3889$\\
9 & 2.3208 & $\le2.3176$ & 2.3547 & $\le7/3$ & 2.3547 & $\le2.3546$\\
10 & 2.2944 & $-$ & 2.2944 & $-$ & 2.3277 & $-$\\
11 & 2.3045 & $\le2.2945$ & 2.3353 & $\le2.2945$ & 2.3353 & $\le2.3255$\\
12 & 2.3333 & $\le2.2945$ & 2.3333 & $\le2.2945$ & 2.3333 & $\le2.3187$\\
13 & 2.2954 & $\le2.2945$ & 2.3122 & $\le2.2945$ & 2.3122 & $\le2.3116$\\
\bottomrule
\end{tabular}
\medskip
\caption{Regular polygons, rounded, and upper bounds. The equations for $m\le5$ are from \cite{GL}, those for $m=6$ from Theorem~\ref{thm:six}, the first of them already from
\cite{IKW} by \eqref{eq:quad}. For $m=3$ and $m=4$ in the
first column all polygons have the value $3$ \cite{GL}. A minus sign means that the search found no better polygon than the regular one.}\label{tab:small}
\end{table}

The following questions remain.
\begin{enumerate}
\item[(1)] Are $t_m=\ctr(P_m)$ and $p_m=c_0(P_m)$ true for $m=10,14,18,\dots$? By Theorem~\ref{thm:symmetric} a counterexample is not centrally symmetric.
\item[(2)] Are $l_5=c_1(P_5)$ and $l_m=c_1(P_m)$ for $m=6,10,14,\dots$ true?
\item[(3)] Are $t_7$, $p_7$, $p_8$ and $p_9$ all equal to $\frac73$? The best polygons that the search found for these four numbers are close to an affine regular hexagon.
\end{enumerate}

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files. They are written in Python, need no other packages and run for less than a minute each. Polygons with given
vertices are treated with whole numbers and fractions, without rounding.

The program \file{verify.py} computes $\ctr$ and $c_0$ of the polygons in \file{polygons.json} from the definition, as hulls of finitely many points. For $c_1$ it checks the bounds
with the quadratic forms of Section~\ref{sec:lines}. It compares the formulas of Proposition~\ref{prop:regular} with the definition for $m\le16$ and checks the comparisons of
Theorem~\ref{thm:no} for all $m\le4000$. It tests Lemmas~\ref{lem:formulas}, \ref{lem:compare} and~\ref{lem:four}, the inequalities in the proof of the last one, Theorem~\ref{thm:symmetric} and
Proposition~\ref{prop:five} on random polygons.

The program \file{second\_check.py} shares no code with the first one. It finds hulls by another method and proves the bounds for $c_1$, up to $10^{-6}$, in another way: it computes the area of the
hull for finitely many lines and uses a bound for the second derivative between them. For hexagons it goes through all coordinates in Case 3 of the proof of
Lemma~\ref{lem:four} that are multiples of $\frac1{24}$.

The proofs use the programs only for the five polygons in Section~\ref{sec:lines}.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the contents.


\begin{thebibliography}{99}
\raggedright

\bibitem{AFZ}
M. Alexander, M. Fradelizi, and A. Zvavitch, Polytopes of maximal volume product, \emph{Discrete Comput. Geom.} \textbf{62} (2019), 583-600.
\href{https://arxiv.org/abs/1708.07914}{arXiv:1708.07914}.

\bibitem{DD06}
Y. Du and R. Ding, On the maximum area pentagon in a planar point set, \emph{Appl. Math. Lett.} \textbf{19} (2006), 1228-1236.
\href{https://doi.org/10.1016/j.aml.2006.01.006}{doi:10.1016/j.aml.2006.01.006}.

\bibitem{DD08}
Y. Du and R. Ding, On maximum area polygons in a planar point set, \emph{Elem. Math.} \textbf{63} (2008), 88-96.
\href{https://doi.org/10.4171/EM/91}{doi:10.4171/EM/91}.

\bibitem{DFT}
Y. Du, H. Feng, and H. Tan, More on the maximum area polygons in a planar point set, \emph{Int. J. Appl. Math.} \textbf{26} (2013), 701-712.
\href{https://doi.org/10.12732/ijam.v26i6.6}{doi:10.12732/ijam.v26i6.6}.

\bibitem{FR}
I. F\'ary and L. R\'edei, Der zentralsymmetrische Kern und die zentralsymmetrische H\"ulle von konvexen K\"orpern, \emph{Math. Ann.} \textbf{122} (1950), 205-220.
\href{https://doi.org/10.1007/BF01342966}{doi:10.1007/BF01342966}.

\bibitem{FMRWY}
R. Fleischer, K. Mehlhorn, G. Rote, E. Welzl, and C. Yap, Simultaneous inner and outer approximation of shapes, \emph{Algorithmica} \textbf{8} (1992), 365-389.
\href{https://doi.org/10.1007/BF01758852}{doi:10.1007/BF01758852}.

\bibitem{G}
\'A. G.Horv\'ath, Volume of convex hull of two bodies and related problems, in: \emph{Discrete Geometry and Symmetry}, Springer Proc. Math. Stat. 234, Springer, Cham, 2018, 201-224.
\href{https://arxiv.org/abs/1509.08859}{arXiv:1509.08859}.

\bibitem{GL}
\'A. G.Horv\'ath and Zs. L\'angi, On the volume of the convex hull of two convex bodies, \emph{Monatsh. Math.} \textbf{174} (2014), 219-229.
\href{https://arxiv.org/abs/1302.6164}{arXiv:1302.6164}.

\bibitem{IKW}
D. Ismailescu, M. J. Kim, and E. Wang, On the maximum area of inscribed polygons, \emph{Elem. Math.} \textbf{76} (2021), 45-61.
\href{https://arxiv.org/abs/2104.12172}{arXiv:2104.12172}.

\bibitem{LW}
Zs. L\'angi and S. Wang, Variants of a theorem of Macbeath in finite dimensional normed spaces, preprint, version 1 of 15 July 2025,
version 3 of 29 December 2025. \href{https://arxiv.org/abs/2507.11496}{arXiv:2507.11496}.

\bibitem{MS}
H. Martini and K. J. Swanepoel, Antinorms and Radon curves, \emph{Aequationes Math.} \textbf{72} (2006), 110-138.
\href{https://arxiv.org/abs/math/0409200}{arXiv:math/0409200}.

\bibitem{MR}
M. Meyer and S. Reisner, On the volume product of polygons, \emph{Abh. Math. Semin. Univ. Hambg.} \textbf{81} (2011), 93-100.
\href{https://doi.org/10.1007/s12188-011-0054-3}{doi:10.1007/s12188-011-0054-3}.

\bibitem{RS}
C. A. Rogers and G. C. Shephard, Some extremal problems for convex bodies, \emph{Mathematika} \textbf{5} (1958), 93-102.
\href{https://doi.org/10.1112/S0025579300001418}{doi:10.1112/S0025579300001418}.

\bibitem{Sas}
E. Sas, \"Uber eine Extremumeigenschaft der Ellipsen, \emph{Compositio Math.} \textbf{6} (1939), 468-470.
\url{http://www.numdam.org/item/CM_1939__6__468_0/}.

\bibitem{Stone}
B. Stone, \emph{Horv\'ath-L\'angi Problem 1: infinite counterfamilies for regular polygons}, preprint, 28 December 2026.
\url{https://github.com/blakestone-x/math}, folder \path{Convex-Geometry/Horvath-Langi-RegularPolygon-Problem1-Infinite-Counterfamilies-20261228}.

\bibitem{SVV}
D. Svrtan, D. Veljan, and V. Volenec, Geometry of pentagons: from Gauss to Robbins, preprint, 2004.
\href{https://arxiv.org/abs/math/0403503}{arXiv:math/0403503}.

\end{thebibliography}
\end{document}